\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Time reversal from proper coordinate views of finite Markov chains},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\one}{\mathbf1}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\DeclareMathOperator{\Var}{Var}
\allowdisplaybreaks[1]
\title{Time reversal from proper coordinate views of finite Markov chains}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a stationary continuous-time Markov chain, recording all but one coordinate can hide the direction of time. We classify this phenomenon on the binary cube with uniform stationary law, positive rates on every single-bit flip and no simultaneous jumps. If every one-coordinate erasure gives a reversible trajectory, then either the full chain is reversible or each flip rate is a constant plus a multiple of the full parity. In this class, two derivatives of each spin autocorrelation recover the full entropy-production rate, although no proper trajectory resolves the global direction. A three-bit example shows why reversible two-frame laws at every lag do not suffice. We then consider a different experiment: the projected generators are known for every initial state. On a finite product alphabet, if at most $r<n$ coordinates change per jump, the autonomous $r$-coordinate generators determine the full generator by inclusion and exclusion. Detailed balance for their marginals of a common positive product law implies full detailed balance. Without the arity bound, for autonomous reversible proper projections of that law, the rates of jumps changing every coordinate determine the missing antisymmetric flux. Reset couplings and counterexamples with correlated stationary laws and ternary alphabets show where these conclusions fail.
\end{abstract}

\section{What do the coordinate records contain?}
Imagine recording two of three switching spins. On a second trial one can exchange a recorded spin for the third. If every such movie plays equally well backwards, does that force equilibrium? For single-spin jumps the answer can be no even when the stationary distribution is exactly uniform. Take an eight-state chain. From a state of parity $p=x_1x_2x_3$, let its three flip rates be
\[
 1+p/3,\qquad 1+p/3,\qquad 1-2p/3 .
\]
In a movie missing spin $j$, flipping this unseen spin exchanges forward and backward dynamics without changing a single recorded frame. All proper movies are reversible. Yet the two directions around microscopic cycles are statistically distinguishable: the full entropy-production rate is $(2/3)\log 10$ per unit time. The observed two-spin rates depend on the unseen spin. It is not legitimate to reconstruct the generator by treating those movies as autonomous two-spin experiments.

Figure~\ref{fig:parity} gives the exact rates and scalar signatures for this example.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{plates/parity-rates.pdf}
\caption{\textbf{Hidden direction, observable magnitude.} In the opening three-spin chain, panel A compares each flip rate on the two parity classes; interchanging the classes exchanges the two directions. Panel B shows exact right-hand derivatives at zero of the stationary autocorrelations, not fitted measurements. They give $|b_i|=\sqrt{D_i}/2$ and hence $(2/3)\log 10$ for the full entropy-production rate under the stationary movie hypotheses of Section~\ref{sec:entropy}.}\label{fig:parity}
\end{figure}

This distinction drives our two results. In Sections~\ref{sec:movie}--\ref{sec:pair}, the data are complete, separate, stationary laws of coordinate trajectories. Minimal linear representations show that every nonequilibrium explanation within the stated cube model must realize the hidden flip mechanism above. In Sections~\ref{sec:auto}--\ref{sec:sharp}, the assumption instead specifies a projected generator for \emph{each full starting state}. Bounded jump arity then gives an inverse by cylinder inversion, without a binary or uniform-law assumption. The binary stationary classification is not a special case of this reconstruction. Nor does an observation of stationary reversibility establish the autonomy needed for it.

Throughout, the generator $L$ of a finite continuous-time Markov chain acts on column observables and distributions are rows. All coordinates are even under reversal. For a strictly positive stationary distribution $\pi$, $L^*=\diag(\pi)^{-1}L^\top\diag(\pi)$ generates the backward stationary process. Denote by $V_S$ the functions of the coordinates in $S$. By a reversible movie we mean equality of all stationary finite-dimensional distributions under time reversal, equivalently equality of the stationary path laws on each finite time interval. A projection is \emph{autonomous} if $LV_S\subseteq V_S$. Then the same restricted generator $L|_{V_S}$ applies from every full initial state with the specified observed coordinates. Knowing the stationary movie law alone does not give this initial-state independence. Indeed the semigroup preserves $V_S$, as does multiplication by observed indicators. Iterating these operations gives all projected joint probabilities, without choosing a conditional distribution of the unobserved coordinates. Proper views throughout are observed separately, not synchronized and pooled into a full record.

\section{Reversibility of entire proper movies}\label{sec:movie}
Write $[n]=\{1,\ldots,n\}$, $F_i$ for the involution flipping bit $i$, and $P(x)=\prod_i x_i$ on $\{-1,1\}^n$. We use $F_i$ for its action on functions as well. Assume $n\ge2$ and
\begin{equation}
 Lf(x)=\sum_i r_i(x)[f(F_i x)-f(x)],\qquad r_i(x)>0,\qquad \mu(x)=2^{-n}\text{ stationary}.
 \label{eq:cube}
\end{equation}
Positivity is required on every cube edge and no simultaneous jumps are allowed. A changing coordinate may depend on all the others.

\begin{theorem}[Stationary movie classification]\label{th:movie}
In \eqref{eq:cube}, every proper movie is reversible if and only if every movie omitting a single coordinate is reversible. This holds precisely on the following two branches:
\begin{enumerate}
\item $r_i(x)=s_i(x_{-i})$ with positive $s_i$, i.e. full detailed balance;
\item $r_i(x)=a_i+b_i P(x)$ with $a_i>|b_i|$, $\sum_i b_i=0$ and $b\ne0$.
\end{enumerate}
On the second branch $F_j L F_j=L^\top$ for every $j$.
\end{theorem}
Erasing additional coordinates preserves a movie symmetry. On the first branch projection preserves reversibility of the full process. On the second, escape occurs at the constant rate $A=\sum_i a_i$, and $F_j$ changes the sign of $P$, just as transposing an edge does. Conjugation by $F_j$ thus reverses the full process under uniform preparation. An observer missing $j$ sees the same path after relabelling. This proves sufficiency including all holding times. The converse occupies the next three steps.

\paragraph{Step 1: infinitesimal observations.}
Let $d_i(x)=[r_i(x)-r_i(F_ix)]/2$ and $s_i(x_{-i})=[r_i(x)+r_i(F_ix)]/2$. Equating the two first-order probabilities of crossing an observed $i$-edge after erasing $j\ne i$ yields $d_i(x)+d_i(F_jx)=0$. The averaging weights agree because $\mu$ is uniform. As $d_i$ is also odd under $F_i$, it is a scalar $b_i$ times the full parity. Stationarity gives $0=\sum_i[r_i(F_ix)-r_i(x)]=-2P(x)\sum_i b_i$. If all $b_i$ vanish we are done. Otherwise removing any one coordinate leaves an active observed index since a nonzero zero-sum vector has at least two nonzero entries. The remaining question is whether the symmetric parts $s_i$ can still vary with the configuration.

\paragraph{Step 2: resolving a two-state fiber.}
Fix omitted coordinate $j$, write the state as $(z,h)$ with $h=x_j$, and let $E_z$ project onto that fiber. Consider the column space spanned by $w(L,E)\one$ for all words in $L$ and the masks $E_z$. It contains the constant-in-$h$ column on each fiber. Choose an active observed $i$ and put $z'=F_i z$. Write $s_i=u+vh$ on a fiber, where $u,v$ do not change between $z$ and $z'$. With $p(z)=\prod_{k\ne j}z_k$, the forward rate at $z$ is $u+[v+b_i p(z)]h$. Its $h$ coefficient cannot vanish at both ends, since $p(z')=-p(z)$ and $b_i\ne0$. Hence at one end $E_z L E_{z'}\one$ separates the two hidden states (with $z,z'$ interchanged if needed). Once both columns on one fiber are spanned, transport to any neighboring fiber by the corresponding masked edge block spans its two columns as well: the block is diagonal in $h$ and both rates are positive. Connectivity proves that the word space is all of $\R^{2^n}$. Distance in the observed cube is at most $n-1$. Thus spanning words need at most $n$ occurrences of $L$ and $n+1$ masks, fusing adjacent matching masks. The same reasoning holds for $L^\top$ with $b$ negated. Transposition then gives the full row spans of $\mu w(L,E)$ and $\mu w(L^\top,E)$.

\paragraph{Step 3: the hidden change of coordinates is forced.}
Equality of the two movie laws implies equality of their scalar word evaluations. For alternating masks and semigroups this is the probability
\[
 \mu E_{z_0} e^{t_1 L} E_{z_1}\cdots e^{t_m L}E_{z_m}\one.
\]
Differentiate at zero. Products of masks simplify, and missing endpoint masks may be summed over; leading or trailing generator factors vanish. Define $T$ by sending $w(L^\top,E)\one$ to $w(L,E)\one$. If a linear combination on the left vanishes, pair its proposed image against every row $\mu u(L,E)$ and use equality of the concatenated scalar words. The image is zero by the full row span. Swapping the two generators proves invertibility. Prepending letters and pairing empty words shows that
\[
 T\one=\one,\quad \mu T=\mu,\quad TE_z=E_zT,\quad LT=TL^\top.
\]
No assumption about nonnegativity or permutation structure of $T$ has been made. It is block diagonal. Each block in the $(1,h)$ basis is $\diag(1,t_z)$, $t_z\ne0$, since uniform row and column sums are preserved. In the same basis the blocks for the edge $z\to z'$ under $L,L^\top$ have the form
\[
 \begin{pmatrix}u&c_+\\c_+&u\end{pmatrix},\quad
 \begin{pmatrix}u&c_-\\c_-&u\end{pmatrix},
 \qquad c_\pm=v\pm b_i p(z).
\]
The diagonal part of the intertwining equation gives $u t_{z'}=t_z u$. As $u>0$, $t_z=t$ is constant. The other entries require $tc_+=c_-$ and $c_+=tc_-$. An active observed index rules out both $c_+=c_-=0$ and $t=1$. Thus $t=-1$ and $T=F_j$. Repeating for each $j$ gives $r_i(F_jx)=r_i(F_i x)$, hence invariance under $F_i F_j$. These flips generate all even flips and act transitively within each parity class. The symmetric parts are therefore constant. This proves Theorem~\ref{th:movie}. In particular, the converse deduces the hidden coordinate swap from stationarity and observed paths; it does not assume in advance that reversal lifts to a permutation of hidden states.

More locally, within the class $r_i=s_i(x_{-i})+b_iP(x)$ with $b\ne0$ and $\sum b_i=0$, the movie erasing $j$ is reversible exactly when every $s_i$, $i\ne j$, is independent of $x_j$. Necessity is Step 3 for that single view. For sufficiency these independences give the off-diagonal conjugations directly and the diagonal follows since $s_j$ is independent of $x_j$ and $\sum b_i=0$.

\begin{corollary}[Finite exact certificate]
For each one-coordinate erasure it is enough to equate forward and reversed mixed Taylor derivatives at zero using at most $2n+3$ masks and total derivative order at most $2n+1$.
\end{corollary}
\begin{proof}
First derivatives yield Step 1. In the nonequilibrium case choose forward and reverse rows and columns from the spanning words of Step 2. Choose reverse bases $U_R,V_R$ and form $U_F,V_F$ using the corresponding forward words. The invertible pairing $U_RV_R=U_FV_F$ gives $T=V_F V_R^{-1}$ and $U_FT=U_R$. Inserting any single letter between the basis words gives $U_FA_F V_F=U_R A_R V_R$, whence $A_F T=T A_R$. Pairing with the empty row and column gives the endpoint identities. Every product used lies within the stated bounds, so Step 3 applies. The number of words need not be small and high derivatives can be poorly conditioned.
\end{proof}

\section{Inferring dissipation without inferring direction}\label{sec:entropy}
The full stationary path-space entropy-production rate is
\[
 \sigma=\sum_{x\ne y}\mu(x)q(x,y)\log\frac{\mu(x)q(x,y)}{\mu(y)q(y,x)},
\]
summed over positive edges in both directions. This measures irreversibility of the path law. An interpretation as heat dissipation requires additional physical assumptions.

\begin{theorem}[Orientation-blind inference]
Under the hypotheses and movie symmetry of Theorem~\ref{th:movie}, for nonnegative lags $t$, let $C_i(t)=\E_\mu[X_i(0)X_i(t)]$, $a_i^{\rm obs}=-C_i'(0+)/2$ and $\beta_i=\sqrt{\max\{0,C_i'(0+)^2-C_i''(0+)\}}/2$. Then
\begin{equation}
 \sigma=\sum_i\beta_i\log\frac{a_i^{\rm obs}+\beta_i}{a_i^{\rm obs}-\beta_i}.
 \label{eq:infer}
\end{equation}
In the driven branch, jets of proper singleton and pair products determine all rates up to simultaneous reversal $b\mapsto-b$ (singletons suffice for $n=2$).
\end{theorem}
\begin{proof}
For $\chi_S=\prod_{i\in S}x_i$, write $A_S=\sum_{i\in S}a_i$ and $B_S=\sum_{i\in S}b_i$. The parity generator acts by
\begin{equation}
 L\chi_S=-2A_S\chi_S-2B_S\chi_{S^c}.
 \label{eq:Walsh}
\end{equation}
Orthonormality of characters and $B_{S^c}=-B_S$ give $C_S'(0+)=-2A_S$ and $C_S''(0+)=4(A_S^2-B_S^2)$ for $C_S(t)=\langle\chi_S,e^{tL}\chi_S\rangle_\mu$. Thus $D_S=C_S'(0+)^2-C_S''(0+)=4B_S^2$. In particular $a_i^{\rm obs}=a_i$, $\beta_i=|b_i|$. Half the vertices have each parity. Averaging the directed edge log ratio yields $b_i\log[(a_i+b_i)/(a_i-b_i)]$ per channel. For $n\ge3$, $(D_{ij}-D_i-D_j)/8=b_i b_j$ gives the off-diagonal entries of $bb^\top$; singleton jets give its diagonal. For $n=2$, use $b_2=-b_1$. The global sign cannot be recovered because the full reversal has the same proper laws.

On the other branch $L=L^\top$ and $Lx_i=-2s_i x_i$, so $C_i'(0+)=-2\E_\mu s_i$, $C_i''(0+)=\|Lx_i\|^2=4\E_\mu s_i^2$. Thus $D_i=-4\Var_\mu s_i\le0$, all $\beta_i=0$ and \eqref{eq:infer} holds without identifying the equilibrium rates.
\end{proof}
For the opening example all slopes are $-2$ and the curvatures are $(32/9,32/9,20/9)$. The rate formula recovers $(2/3)\log 10$ using no directed current of a proper view. More directly $(\log C_i)''(0+)=-4b_i^2$ on an active spin. A stationary finite-state reversible all-even Markov chain has centered-observable autocorrelations that are nonnegative sums of decaying real exponentials, hence log-convex when positive. A reversible scalar movie need not admit an equilibrium realization of this kind. For instance, in the opening example with $\omega=\sqrt7/3$, the complementary-character block gives
\[
 C_3(t)=e^{-3t}\bigl(\cos(\omega t)+\omega^{-1}\sin(\omega t)\bigr).
\]
At $t=\pi/\omega$ this is negative despite the reversible one-spin movie. Thus an all-even finite-state reversible Markov explanation fails even for that scalar record. The singleton slopes and curvatures evaluate \eqref{eq:infer} \emph{once} the structural and joint proper-movie hypotheses have been established. They do not certify those hypotheses or minimize dissipation over other hidden models.

\paragraph{Hidden-state dimension.}
For nonempty proper $S$, put $H=S^c$, $h=\prod_{j\in H}x_j$ and $p=h\prod_{i\in S}x_i$. The pair $(X_S,h)$ is itself a chain: visible flip $i$ has rate $a_i+b_i p$ and each hidden jump flips $h$, at total rate $A_H+B_H p$. We have $A_H>|B_H|$ and $B_H=-B_S$. If any visible $b_i\ne0$, the spanning-fiber argument of Section~\ref{sec:movie} on this reduced cube makes both row and column spaces full. The matrix of word pairings has rank $2^{|S|+1}$, so any linear hidden representation has at least this dimension. In particular the stationary observed process is not Markov on its $2^{|S|}$ visible states. Otherwise it is an autonomous product of constant-rate flips, of minimal dimension $2^{|S|}$ since the disjoint single-frame masks are independent. Failure of strong lumpability alone would not have established stationary non-Markovianity.

\paragraph{Fluctuations of the hidden current.}
Write $\eta_i=\log[(a_i+b_i)/(a_i-b_i)]$ and let $J_i(T)$ sum pre-jump parities on channel $i$ up to time $T$. The log ratio $\Sigma_T$ of full forward and reversed path densities is $\sum_i\eta_iJ_i(T)$: uniform endpoints and equal escape rates cancel. The compensator gives $\E J_i(T)=Tb_i$. Since every jump flips parity, $\sum_iJ_i(T)=[P(X_0)-P(X_T)]/2$ is a boundary term. Put
\[
 C_+(\lambda)=\sum_i(a_i+b_i)e^{-\lambda\eta_i},\quad
 C_-(\lambda)=\sum_i(a_i-b_i)e^{\lambda\eta_i},\quad w=\sqrt{C_+C_-}.
\]
The tilted generator leaves parity functions invariant, with diagonal $-A$ and off-diagonals $C_+,C_-$. Squaring its centered two-by-two block gives $w^2I$. Since the terminal observable is $\one$ and the initial parity is uniform,
\[
 \E e^{-\lambda\Sigma_T}=e^{-AT}\left[\cosh(wT)+\frac{C_++C_-}{2w}\sinh(wT)\right].
\]
The limiting logarithmic generating rate is $-A+w$. The finite-time expression is invariant under $\lambda\mapsto1-\lambda$, which exchanges $C_+,C_-$. Equation~\eqref{eq:Walsh} gives each complementary pair eigenvalues $-A\pm\sqrt{(A-2A_S)^2-4B_S^2}$. Imaginary parts are possible. The symmetric part is $\sum_i a_i(F_i-I)$, so for mean-zero observables differentiation of the squared norm gives $\|e^{tL}f\|_2\le e^{-2t\min_i a_i}\|f\|_2$. This is not a dimension-independent worst-state total variation estimate.

\paragraph{An affinity support test without uniformity.}
For arbitrary positive stationary $\pi$ let $f_i(x)=\pi(x)r_i(x)$. If $\log[f_i(x)/f_i(F_ix)]$ depends only on $C_i\ni i$, put $G_i(z)=\sum_{x_{C_i}=z} f_i(x)$. Then
\[
 \frac{f_i(x)}{f_i(F_ix)}=\frac{G_i(z)}{G_i(F_i z)},\qquad
 \sigma_i=\sum_z G_i(z)\log\frac{G_i(z)}{G_i(F_i z)} .
\]
The ratio is constant across the summed fibers and the hidden coordinates are paired bijectively. $G_i$ is the linear coefficient of the observed $i$-edge probability in time. A nonzero affinity is visible on its support even if the rate itself needs further coordinates. For Gibbs laws the support includes both the rate ratio and the union of energy terms meeting the flipped site.

\section{Two frames are not an entire movie}\label{sec:pair}
First-order flux cancellation permits the whole family $r_i=s_i(x_{-i})+b_iP$. For example take $n=3$, base rates one, parity coefficients $(b,b,-2b)$, and add $c x_2$ to $r_1$. With $|b|+|c|<1$ and $2|b|<1$, all proper infinitesimal currents vanish. Yet $\langle x_3,L^2 x_1\rangle=8bc$ whereas $\langle x_1,L^2 x_3\rangle=-8bc$. The two-frame asymmetry starts at $8bc\,t^2$. A more demanding test preserves every proper two-frame law for every lag.

\begin{proposition}
For three spins, take $|b|(1+|c|)<1$, $2|b|<1$ and
\[
 r_1=r_2=1+bc x_3+bP,\qquad r_3=1-2bP .
\]
The uniform law is stationary. Every proper two-frame distribution is reversible at every lag. If $bc\ne0$, the joint movie of spins 1 and 2 is not reversible.
\end{proposition}
\begin{proof}
Only the parity parts enter the stationary flux divergence, and their sum vanishes. Index Walsh characters by masks $U=0,\ldots,7$ with coordinate $i$ assigned bit $2^{i-1}$. For $W_{UV}=\langle\chi_U,L\chi_V\rangle$ the polynomial recurrence is
\[
 W e_V=-2|V|e_V-2b\bigl(|V\cap\{1,2\}|-2\one_{3\in V}\bigr)e_{V\triangle[3]}
       -2bc|V\cap\{1,2\}|e_{V\triangle\{3\}} .
\]
The exact entry test in $\mathbb Z[b,c]$ gives
\[
\begin{array}{c|rrrrrrrr}
 k&0&1&2&3&4&5&6&7\\\hline
 \#\{(U,V): U\cup V\ne[3],\ (W^k-(W^k)^\top)_{UV}\ne0\}
 &0&0&0&0&0&0&0&0
\end{array}
\]
by initializing columns $v_V=e_V$, comparing $v_V[U]$ with $v_U[V]$ and replacing each column by $Wv_V$ seven times. Cayley--Hamilton gives the same symmetries for $e^{tW}$. Cylinder indicators are combinations of characters supported on the observed set.

Reversal exchanges the end observables and reads the waiting times in reverse order (first $s$, then $t$):
\begin{align*}
 M(t,s)&=\E[X_1(0)X_1(t)(X_1X_2)(t+s)],\\
 M_{\rm rev}(t,s)&=\E[(X_1X_2)(0)X_1(s)X_1(t+s)] .
\end{align*} Multiplication by $x_1$ has Walsh matrix $D e_V=e_{V\triangle\{1\}}$. The coefficient of $t^p s^q$ is the $(1,3)$ entry of $[W^p D W^q-(W^\top)^pD(W^\top)^q]/(p!q!)$. For $p+q\le3$ the only nonzero coefficient is $(p,q)=(1,2)$, equal to $32b^2c$. Hence $M(t,s)-M_{\rm rev}(t,s)=32b^2c\,ts^2+O((t+s)^4)$ at the origin. When $bc\ne0$, taking $s=t>0$ sufficiently small distinguishes the laws. This moment test uses only the visible coordinates, not the unobserved spin.
\end{proof}
Figure~\ref{fig:frame} compares the two exact tests.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{plates/frame-tests.pdf}
\caption{\textbf{Two frames versus three in the perturbed parity family.} Left: the entries count nonzero antisymmetric comparisons for $k=0,\ldots,7$ for character pairs supported together in a proper view. This symbolic certificate extends to all lags. Right: a schematic of the actual three-time observable in the proof. At $b=c=1/5$, the coefficient of $ts^2$ in the forward-minus-reversed moment is exactly $32/125$; it is a Taylor coefficient, not a finite-lag probability.}\label{fig:frame}
\end{figure}

The distinction from the earlier noisy XOR model~\cite{lynn2} appears in small records. In its asynchronous discrete-time example take input flip and error parameters $1/3,1/4$. In binary lexicographic order, the stationary \mbox{weights} are $(17,11,11,17,11,17,17,11)/112$. For the projected input/output word $00,10,11$, summing over the two hidden input values gives $17/(112\cdot9\cdot4)+11/(112\cdot9\cdot12)=31/6048$. The reverse has $17/(112\cdot12\cdot9)+11/(112\cdot4\cdot9)=25/6048$. Its reversible one-transition statistic does not assert a reversible movie.

\section{Autonomous projections reconstruct bounded-arity dynamics}\label{sec:auto}
Now let $\Omega=\prod_{i=1}^n E_i$ with $2\le m_i=|E_i|<\infty$. Set $D(x,y)=\{i:x_i\ne y_i\}$. A generator has \emph{arity at most $r$} if $q(x,y)=0$ when $|D(x,y)|>r$. This bounds how many coordinates a jump changes, not how many determine its rate. Assume $1\le r<n$. For an autonomous $B$-projection let $L_B$ denote the restricted generator, $L_\emptyset=0$, and let $\widehat L_B$ be its identity lift:
\[
 \widehat L_B(x,y)=L_B(x_B,y_B)\one_{x_{B^c}=y_{B^c}} .
\]
This freezes the omitted coordinates. In particular it is not an average over their conditional distribution.

\begin{theorem}[Autonomous reconstruction]\label{th:recon}
If $L$ has arity at most $r$ and every $r$-coordinate projection is autonomous, then all projections are autonomous. With $\Delta_A=\sum_{B\subseteq A}(-1)^{|A|-|B|}\widehat L_B$, the entire generator is
\begin{equation}\label{eq:mob}\begin{aligned}
 L&=\sum_{1\le |A|\le r}\Delta_A\\
  &=\sum_{1\le|B|\le r}(-1)^{r-|B|}
       \binom{n-|B|-1}{r-|B|}\widehat L_B .
\end{aligned}\end{equation}
This identification is linear and does not require reversibility or a specified full stationary distribution.
\end{theorem}
\begin{proof}
For $|T|\le r$, $V_T$ is the intersection of $V_S$ over all $r$-sets $S$ containing $T$. Each coordinate outside $T$ can be excluded by one such $S$ since $r<n$. This gives descent and compatibility of restrictions. For a product observable on $T$, $\widehat L_B$ acts on its $B\cap T$ factors by $L_{B\cap T}$ and leaves the other factors unchanged. By linearity this determines its action on $V_T$. The evaluation depends only on $B\cap T$ and remains valid for arbitrary $|T|$ whenever $|B|\le r$. If $A\not\subseteq T$, pair the terms indexed by $B$ and $B\cup\{i\}$ for $i\in A\setminus T$. This gives $\Delta_A V_T=0$. For $|T|\le r$ the sum of the surviving $\Delta_A$, $A\subseteq T$, equals $L_T$ on $V_T$ by inversion of the subset sum.

The right side $K$ of \eqref{eq:mob} has arity at most $r$. Thus $R=L-K$ has the same support bound and kills $V_T$ for $|T|\le r$. Fix $x$ and choose $A$ of size $r$ with a target $y_A$ differing from $x_A$ in all positions. Apply $R$ to the indicator of that target cylinder at $x$. The sole potentially nonzero term is $R(x,(y_A,x_{A^c}))$, since any further change would exceed the cutoff. It vanishes. Descending on $|A|$ removes each smaller off-diagonal entry after the strict supersets have vanished. Finally $R\one=0$ fixes the diagonal. The second formula follows from summing the alternating binomial coefficients of each $\widehat L_B$. On any larger $V_T$, each summand either vanishes or acts entirely inside $T$. Hence autonomy propagates upward as claimed.
\end{proof}

\paragraph{Pointwise inversion without autonomy.}
Fix a starting state $x$. For $\emptyset\ne B$, $|B|\le r$, and targets differing from $x$ throughout $B$, set $g_B(x;z_B)=\sum_{w_B=z_B}q(x,w)$, a cylinder-transition rate. For $A=D(x,y)\ne\emptyset$,
\[
 q(x,y)=\sum_{\substack{B\supseteq A\\|B|\le r}}(-1)^{|B|-|A|}
   \sum_{\substack{z_i\ne x_i\\i\in B\setminus A}}
       g_B(x;y_A,z_{B\setminus A}) .
\]
Each true change set $C\supseteq A$ contributes with coefficient $\sum_{A\subseteq B\subseteq C}(-1)^{|B|-|A|}=\one_{C=A}$. If all input errors are bounded by $\delta$, absolute rate error is bounded by $\delta\sum_{B\supseteq A,\,|B|\le r}\prod_{i\in B\setminus A}(m_i-1)$. This is propagation of rate error under a known arity bound, not an estimate of autonomy from finite samples. In the autonomous case $g_B$ is an entry of $L_B$, giving an additive decomposition of the rate over possibly larger supports than $A$. The inversion and the operator proof also hold for a downward closed family of allowed change sets if autonomy on each member is assumed. Mere knowledge of arbitrary maximal views does not give the descent step in general.

\section{Product equilibrium and the missing top interaction}
Fix a positive product distribution $\mu=\bigotimes_i\mu_i$. Marginal detailed balance in this section means self-adjointness for the indicated $\mu_S$, not merely existence of some stationary marginal law.

\begin{theorem}[Equilibrium and contrast classification]\label{th:product}
Assume Theorem~\ref{th:recon} and detailed balance on every $r$-set. Then $L$ satisfies full detailed balance and $\mu$ is stationary. Write
\[
 H_i=\{f:\mu_i(f)=0\},\quad H_A=\bigotimes_{i\in A}H_i,\qquad
 d_A=\prod_{i\in A}(m_i-1).
\]
The generators in this class are exactly the sums $\sum_{1\le|A|\le r}\widehat K_A$, with $K_A$ arbitrary self-adjoint on $H_A$ and zero on its orthogonal complement in $L^2(\mu_A)$, subject to nonnegative off-diagonal entries of the \emph{sum}. The representation is unique. The dimension of the real span of the cone is $\sum_{1\le|A|\le r}d_A(d_A+1)/2$.
\end{theorem}
\begin{proof}
Self-adjointness descends to smaller invariant coordinate subspaces. Product factorization makes each identity lift self-adjoint on the whole space. By \eqref{eq:mob}, so is $L$. As $L\one=0$, $\mu L=0$. On $E_A$, the inclusion--exclusion term annihilates all functions of proper subsets. Their span has orthogonal complement exactly $H_A$, by expanding the tensor product of the coordinate constant and centered spaces. Self-adjointness confines the range to $H_A$ as well. Conversely an operator supported on $H_A$ kills functions ignoring a coordinate of $A$ and its lift preserves any view containing $A$. Its lift has arity at most $|A|$, is self-adjoint and kills constants. Taking all sums therefore gives exactly the claimed space, with uniqueness by extraction of the inclusion--exclusion terms. Each real self-adjoint block contributes $d_A(d_A+1)/2$ parameters. Sums of product-reset generators on each allowed support have positive rates on every allowed edge, supplying a relative interior point. This proves the dimension claim. Each larger autonomous restriction is reversible by restriction of $L$.
\end{proof}
Neither the individual $K_A$ nor the lifts in \eqref{eq:mob} with their signed coefficients need be positive generators. Requiring each connected term to be a jump channel would change the statement. For example, the two-site contribution of a product reset subtracts its single-site resets and can have negative single-site entries even though the physical generator has none.

\paragraph{Uniform binary cube.}
Every $H_A$ is one-dimensional, so the Walsh basis diagonalizes $L$. In fact each available multi-flip has constant nonnegative rate $c_A$. To see the explicit inverse write $L\chi_T=-2b_T\chi_T$ for $1\le|T|\le r$. Then $b_T=\sum_{A}M_{T,A}c_A(x)$ with $M_{T,A}=\one_{|T\cap A|\ {\rm odd}}$. Let $Z_{T,B}=\one_{B\subseteq T}$ on the same nonempty order-bounded sets. The binomial identity $\sum_{\emptyset\ne B\subseteq T\cap A}(-2)^{|B|-1}=M_{T,A}$ gives $M=Z\diag((-2)^{|B|-1})Z^\top$. Ordering the sets by size makes $Z$ triangular with unit diagonal. Thus
\[
 M^{-1}=Z^{-\top}\diag((-2)^{1-|B|})Z^{-1},\qquad
 \det M=\prod_{k=1}^{r}(-2)^{(k-1)\binom nk}.
\]
It follows that $c=M^{-1}b$ independently of $x$. The inversion itself is pointwise algebra: for an arbitrary arity-bounded binary generator it still gives $c(x)$ if one supplies $b_T(x)=-\chi_T(x)(L\chi_T)(x)/2$. Here the dynamics, not the matrix inversion, forces those inputs to be constant. This does not extend to biased binary products: even a single-coordinate biased reset has flip rate proportional to $\mu_i(-x_i)$.

\begin{theorem}[Completion from fully changed targets]\label{th:top}
Suppose every proper projection is autonomous and reversible for the marginals of a positive product $\mu$, without any arity bound. Let $K=\sum_{\emptyset\ne A\subsetneq[n]}\Delta_A$, built only from the proper restrictions. From the fully changed rates $h_x(z)=q(x,z)$, $D(x,z)=[n]$, form
\begin{equation}
 R_h(x,y)=(-1)^{n-|A|}\!
   \sum_{\substack{z_i\ne x_i\\i\in A^c}}
          h_x(y_A,z_{A^c}),\qquad A=D(x,y).
 \label{eq:completion}
\end{equation}
This includes $y=x$. Then $L=K+R_h$, and the entire antisymmetric flux matrix is $\diag(\mu)R_h-R_h^\top\diag(\mu)$, of rank at most $2d_{[n]}$. It is a matrix of stationary currents only when $\mu L=0$. Detailed balance of the proper restrictions does not itself impose this last condition.
\end{theorem}
\begin{proof}
As in Theorem~\ref{th:recon}, $K$ agrees with $L$ on every proper coordinate function. Thus each row of $R=L-K$ sums to zero along any one target coordinate with the others fixed. Every unchanged target coordinate $y_i=x_i$ may therefore be replaced by the negative sum of all differing choices. Doing so for each unchanged position gives \eqref{eq:completion}, since $K$ has no fully changed entries. Product detailed balance makes $K$ self-adjoint. The domain annihilated by $R$ has codimension $d_{[n]}$, hence $\rank R\le d_{[n]}$ and the antisymmetric difference has at most twice that rank.
\end{proof}
For compatible proper restrictions and specified $h$, the formula is also a uniqueness and existence test: $R_h$ has zero proper target sums by cancellation, so $K+R_h$ has the correct restrictions. It is a generator if all off-diagonals are nonnegative. Full $\mu$-stationarity requires $\mu R_h=0$, not just the proper stationary laws. For binary coordinates write $h(x)=q(x,-x)$. Then
\[
 \mu(x)q(x,y)-\mu(y)q(y,x)
 =(-1)^nP(x)P(y)[\mu(x)h(x)-\mu(y)h(y)].
\]
Detailed balance is equivalent to constancy of $\mu h$, and antisymmetric flux has rank at most two. All eigenvalues are real in this binary setting even without full detailed balance: $K$ is diagonal in the product contrast basis (each lift is scalar on or annihilates each basis vector); $R_h$ can act only on the top column. Ordering that column last gives a triangular real matrix.

\section{Sharp examples and the boundaries of the conclusions}\label{sec:sharp}
\paragraph{One more changed coordinate is enough.}
For $m=r+1$ coordinates and positive product $\mu$, let $u$ be a nonzero centered function of one coordinate and $v$ a nonzero product of centered functions of all coordinates. Put $Pf=\mu(f)\one$ (here $P$ is an operator), $Af=u\mu(vf)$ and
\[
 L=\gamma(P-I)+\epsilon A,\qquad
 q(x,y)=\mu(y)[\gamma+\epsilon u(x)v(y)]\quad(x\ne y).
\]
Assume $0<|\epsilon|\max_{x,y}|u(x)v(y)|<\gamma$. All full jumps have positive rates; $\mu$ is stationary since $u$ is centered. Since $A$ kills all proper functions, every proper restriction is exactly the equilibrium reset generator. Its law from any projected initial state is independent of $\epsilon$. A reset attempt need not change the visible state: on a uniform binary $S$-view, attempts occur at rate $\gamma$ but actual visible jumps at $\gamma(1-2^{-|S|})$. But $A\ne A^*$ since $u,v$ are orthogonal nonzero vectors. The arity is exactly $r+1$. Adding independent equilibrium coordinates embeds the example for larger $n$. Every view of size at most $r$ still misses a driven coordinate and stays reversible. A larger proper view can now contain the entire driven block, so the all-proper claim pertains to $n=r+1$. Since $A^2=AP=PA=0$,
\[
 e^{tL}=P+e^{-\gamma t}[I-P+t\epsilon A].
\]
For uniform binary variables take $u=x_1$, $v=\prod_i x_i$ and $N=2^m$. The full part--whole correlation asymmetry is $\langle u,e^{tL}v\rangle-\langle v,e^{tL}u\rangle=\epsilon te^{-\gamma t}$; the stationary spectrum is $0,-\gamma$ with multiplicities $1,N-1$. Mean activity is $\gamma(1-1/N)$ because $\mathrm{tr}(A)=0$. The four sign pairs $(u(x),v(x))$ occur equally often. Of the ordered state pairs, $N^2/4$ give $(u(x)v(y),u(y)v(x))=(+1,-1)$ and the same number the reverse. The remaining edges contribute zero. Hence
\[
 \sigma=\frac{\epsilon}{2}\log\frac{\gamma+\epsilon}{\gamma-\epsilon}.
\]
It diverges as $|\epsilon|\uparrow\gamma$ at fixed activity, spectrum and proper laws, without uniform positive lower rate bounds in the limit. Unlike \eqref{eq:infer}, these views do not determine the dissipation. At $m=2$, $\gamma=1$, $\epsilon=1/2$, the opposing fluxes between $(+,+)$ and $(+,-)$ are $1/32$ and $3/32$, although both one-spin views are unbiased equilibrium flips.

\paragraph{Product structure cannot be dropped.}
On three spins, $0<\rho<1/3$, allow only single and double flips with
\[
 c_{ij}(x)=\tfrac14(1+3\rho x_ix_j),\qquad
 c_i(x)=\tfrac12-\tfrac{3\rho}{4}x_i(x_j+x_k)
 \quad(\{i,j,k\}=[3]).
\]
The stationary distribution is $\pi(x)=[1+\rho\sum_{i<j}x_i x_j]/8$. In fact $Lx_i=-2x_i$, $L(x_ix_j)=-3(x_ix_j-\rho)$ and $L(x_1x_2x_3)=-3x_1x_2x_3+3\rho\sum_i x_i$. The displayed law annihilates all these derivatives, and the characters form a basis. Every singleton flips at rate one. For the pair $i,j$ each single flip has rate $1-c_{ij}=3(1-\rho x_ix_j)/4$, and a joint flip has rate $c_{ij}$. Multiplying the single rate by $\pi_{ij}=(1+\rho x_ix_j)/4$ gives a constant, while joint flips preserve $x_ix_j$. Hence the projections are autonomous and reversible for consistent marginal laws. Yet at $\rho=1/10$, the stationary current from $(+,+,+)$ to $(-,-,+)$ is $13/800$. This is an arity-two counterexample to replacing the product hypothesis by consistency of correlated equilibrium marginals.

Figure~\ref{fig:invert} separates the autonomy assumption used for reconstruction from the extra product assumption used for detailed balance.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{plates/autonomous-inversion.pdf}
\caption{\textbf{Reconstruction and equilibrium are separate claims.} Left: three two-coordinate lifts minus three one-coordinate lifts in the exact formula~\eqref{eq:mob}, shown schematically for $n=3$, $r=2$. It requires autonomous two-coordinate views, not a product stationary law. Right: in the correlated model with $\rho=1/10$, the indicated two-spin flip has a nonzero full stationary current despite reversible autonomous pairs. This is not a counterexample to reconstruction.}\label{fig:invert}
\end{figure}

\paragraph{Larger alphabets permit more than a rank-two drive.}
On two ternary coordinates use uniform $\mu$, $a=(1,-1,0)^\top$, $b=(1,1,-2)^\top$. Take
\[
 \begin{split}
 (U_1,U_2,U_3,U_4)&=(a\otimes\one,b\otimes\one,\one\otimes a,\one\otimes b),\\
 (V_1,V_2,V_3,V_4)&=(a\otimes a,a\otimes b,b\otimes a,b\otimes b).
 \end{split}
\]
In $L=P-I+\sum_{j=1}^4 U_j V_j^\top/9000$ the perturbation maps the full four-dimensional top contrast space isomorphically onto the proper nonconstant contrast space and kills that latter space. The bases are orthogonal and centered. Every perturbation entry has magnitude at most $32/9000<1/9$, so positivity, uniform stationarity and equilibrium reset marginals all hold. On the direct sum of the two spaces the antisymmetric part is an off-diagonal matrix with two invertible four-dimensional blocks, of rank eight, attaining Theorem~\ref{th:top}. Alternatively take the perturbation $(V_1V_2^\top-V_2V_1^\top)/9000$. The same positivity and projected laws hold. The squared norms of $V_1,V_2$ are $4,12$, so the two eigenvalues on their span are $-1\pm i\sqrt3/2250$. A real full spectrum is a binary conclusion, not a finite-alphabet one.

\paragraph{Checks and interpretation.}
The small certificates distinguish algebraic tests from sampled trajectory comparisons. For the three-spin parity example the matrix generator reproduces the exact scalar curvatures used in Section~\ref{sec:entropy}. For the perturbed pair-law example the exact eight-dimensional polynomial recurrence proves all-lag symmetry; a matrix exponential at $b=c=1/5,t=0.02,s=0.03$ gives a three-frame difference of about $3.85\times10^{-6}$. For arity two on alphabets $(2,3,2)$ and $(3,3,2)$, one can impose the autonomous rate-sum and detailed-balance equations directly rather than parameterizing contrast blocks. The respective systems on 108 and 234 allowed rates have ranks 96 and 211, giving nullities 12 and 23. These agree with the block counts and do not underpin the general proof. None of the exact tests yields a finite-sample confidence level for movie reversibility, a protocol for certifying approximate autonomy, or a robust entropy bound under uncertain jump support.

\paragraph{Relation to earlier results.}
Local time-direction statistics and their order decompositions are studied in~\cite{lynn1,lynn2}. Reversal under a hidden observation and distinctions among two- and higher-time marginals appear in Chen~\cite{chen}. The scalar-word and rank arguments use classical linear realizations of hidden Markov processes~\cite{ephraim}. The model-specific part of Theorem~\ref{th:movie} is the two-state fiber observability and the forcing of a single hidden permutation from an unrestricted linear similarity. Skinner and Dunkel~\cite{skinner} infer entropy bounds in partially observed systems; \eqref{eq:infer} is an exact rate in a restricted model, not a bound for all networks consistent with a movie.

The invariant-subspace test is the familiar strong marginal consistency condition~\cite{bielecki}; its relation to reversal and lumpability is studied in~\cite{marin}. Ball and Yeo~\cite{ball} treat marginalisability without simultaneous jumps. In particular, arity one in Theorem~\ref{th:recon} yields a sum of independent coordinate generators, not independence of initially correlated coordinates. Kuljus and Lember~\cite{kuljus} give direct two-component precedents with reversible Markov components and a nonreversible joint chain. Existence of such couplings alone is therefore not the point of the examples. The inverse result here combines all overlapping order-$r$ projections with an exact restriction on the supports of transitions. One-way semicausal generator normal forms~\cite{has} address a related but different constraint. We do not assert that hidden irreversibility, independence at arity one, or subset inversion itself is new.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed research and validation methods, and oversaw the work. OpenAI Astra 6.2 Ultra assisted with preparation of this manuscript and replay of the finite computations. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}